\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array,microtype,longtable}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Mean exceedance for eight equal exceptional Bernoulli weights},pdfauthor={Robert Barritz},pdfsubject={Candidate results on two-valued Bernoulli sums}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\renewcommand{\Pr}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\Q}{\overline\Phi}
\newcommand{\file}[1]{\nolinkurl{#1}}
\begin{document}
\begin{center}
{\LARGE\bfseries Mean exceedance for eight equal exceptional Bernoulli weights\par}
\vspace{0.7em}
Robert Barritz\par
{\small\bfseries Prepared with substantive AI assistance\par}
\vspace{0.4em}
{\small Preprint \textperiodcentered\ Version 1 \textperiodcentered\ 4 November 2026\par}
\end{center}
\begin{abstract}
We give a candidate proof of the mean-exceedance inequality for a
normalized Bernoulli sum with eight equal weights and any number of
other equal weights, with either weight order. For common bias
$0<p<1/3$, the probability of strictly exceeding the mean is at least
$p$; the non-strict event includes the closed endpoint.
The proof reduces real weights to rational capacity endpoints,
reflects three pairs of conditional binomial tails, and retains the
middle three tails. An additional coefficient inequality handles the
range in which the two upper Gaussian shifts reverse order.
Explicit analytic bounds cover every ordinary multiplicity at least
100. Complete exact calculations cover the remaining 480,600
endpoints and 1,584 binomial faces. Direct treatment of small cases
makes this proof independent of earlier candidate family theorems as
mathematical inputs.
\end{abstract}
\noindent\textbf{Assurance status.}
The stated result and its new supporting lemmas are provisional
candidate results. They have written arguments, exact polynomial
certificates, two internal exact finite implementations and a separately
written Claude exact checker. The internal implementations share a provider;
all three use the paper's mathematical specification. Claude also examined
the written argument, with its scope and exposure limits recorded in the support.
The general reduction and analytic arguments have not received complete
mechanical verification or qualified human mathematical examination
sufficient to treat the whole result as established. No human
mathematical examination of this manuscript is recorded.

\section{The result and its increment}\label{sec:result}
Let $Y\sim\Bin(8,p)$ and $X\sim\Bin(n,p)$ be independent and put
\[
 Z=aY+bX,\qquad a,b\ge0,\qquad 8a+nb=1.
\]
Thus $\E Z=p$. Exceptional and ordinary distinguish the two classes;
they impose no order on $a$ and $b$.

\begin{theorem}[Candidate mean-exceedance result]\label{thm:k8}
For every integer $n\ge1$ and $a,b\ge0$ with $8a+nb=1$,
\begin{align}
 \Pr[aY+bX>p]&\ge p &&(0<p<1/3),\label{eq:main-strict}\\
 \Pr[aY+bX\ge p]&\ge p &&(0\le p\le1/3).\label{eq:main-weak}
\end{align}
Both weight orders, equal weights and zero-weight faces are included.
\end{theorem}

Milojevi\'c and Sudakov~\cite{MS} conjecture the weak inequality for
arbitrary normalized nonnegative weights on $[0,1/3]$. Their paper
proves the small-bias range $p\le10^{-46}$ and explains its connection
to the Manickam--Mikl\'os--Singhi problem. It attributes reciprocal-bias
couplings to Alon, Emek, Feldman and Tennenholtz. In the published ALEA
edition, Fokkink--Meester--Pelekis~\cite[Proposition 4.5]{FMP} gives
strict reciprocal-bias points after complementation; its Theorem 4.4
has a separated threshold. These points alone do not supply the full
continuous interval here.

The closest prior account is the author's consolidation for a positive
weight class of size at most seven~\cite{TV7}. If $1\le n\le7$, class
exchange already puts the present statement in that account's scope.
The additional unequal positive shapes have both class sizes at least
eight, hence at least sixteen positive coordinates. The earlier
framework supplies the capacity, propagation, reflection and retained-tail
strategy. This note adds a family-specific coefficient comparison,
not a new general reduction or an arbitrary-multiplicity theorem.
All eight earlier published papers remain as published.

The mathematical obstacle can be stated before the details. The
retained tails lead to a Gaussian expression involving shifts
$8p-2$ and $3-8p$. Their order changes at $p=5/16$; the endpoint-minimum
argument from the seven-weight case no longer applies throughout the
upper chamber. We prove the extra coefficient condition that makes
that expression monotone after the reversal. The other useful change
is a standalone dependency path: direct small-$n$ and face checks
replace earlier candidate-family and equal-binomial theorem inputs.
The common framework is repeated only where needed to make that path
inspectable.

No worldwide priority or first-ever claim for the classical reflection
ingredients is made. The original Perrin--Redside article~\cite{Perrin}
remains unread. A current statement-level screen of Han--Nie's
30 October version~\cite{HanNie} found no direct full-interval
implication for this family: its refined bound has a shifted threshold
and an additional conditional-mean parameter. This is not an exclusion
of every limiting or indirect argument. Both aiXiv services were
checked; coverage limits are recorded in the source report.

Here is the proof order. Section~\ref{red:section} reduces original
real weights to capacity endpoints and identifies every boundary.
Section~\ref{ana:section} proves the unbounded analytic range using
retained conditional tails. Section~\ref{sec:finite} closes the finite
remainder by an explicit integer predicate. Proposition~\ref{red:composition}
then gives Theorem~\ref{thm:k8}.

\section{From real weights to rational capacity endpoints}\label{red:section}
The reduction replaces arbitrary real weights by rational configurations
for bounded ordinary multiplicity.  Compact minimization retains
zero-weight faces and flat minima, and an increasing-event inequality
returns the bound to the original weights and bias.  This is the common
mechanism used for seven exceptions~\cite{TV7}.  We give it here for eight
exceptions, including small ordinary multiplicities, without using an
earlier family theorem as a proof input.

\begin{lemma}[Propagation for a fixed increasing event]\label{red:propagation}
Let $\mathcal A$ be an increasing event on finitely many independent
Bernoulli bits and $h(u)=\Pr_u(\mathcal A)$.  If $h(t)\ge t$ for some $t$ with
$0<t\le\alpha<1$, then $h(\alpha)\ge\alpha$.
\end{lemma}
\begin{proof}
For its indicator $f$, variance tensorization gives
\[
 h(u)(1-h(u))\le\sum_\ell\mathbb E_u
 [\operatorname{Var}_u(f\mid\hbox{all bits except }\ell)].
\]
With the other bits fixed, the difference of the indicator's values at
bit one and bit zero is either zero or one.  The $\ell$th summand is
therefore $u(1-u)$ times the probability that this bit is pivotal.
Differentiation of the product measure gives $h'(u)$ as the sum of
these pivotal probabilities, so
\[
 h(u)(1-h(u))\le u(1-u)h'(u).
\]
For a nonconstant event $0<h(u)<1$ on $(0,1)$; hence
$\log(h(u)/(1-h(u)))-\log(u/(1-u))$ is nondecreasing.
Its value at $t$ is nonnegative.  A constant event satisfying the premise
has probability one.  The event is fixed throughout the differentiation.
\end{proof}

Fix $n\ge1$, $a,b\ge0$ with $8a+nb=1$ and original bias
$\alpha\in(0,1/3)$.  If a coordinate has weight greater than $\alpha$,
its successful bit already gives a winning event of probability
$\alpha$.  Otherwise let $D$ be the subsets whose original weight is at
most $\alpha$.  This is a downset invariant under within-class
permutations and containing every singleton.  Its capacity is
\begin{equation}\label{red:capacity}
 t=\min_{\substack{c_\ell\ge0\\\sum_\ell c_\ell=1}}
       \max_{S\in D}\sum_{\ell\in S}c_\ell .
\end{equation}
Compactness gives a minimizer.  Convexity and averaging over within-class
permutations give a minimizing vector constant on each class.
Let $r_i$ be the greatest ordinary count in row $i$ of $D$, omitting
absent rows.  With exceptional-to-ordinary ratio $\rho$, the normalized
weights are $\rho/(n+8\rho)$ and $1/(n+8\rho)$; thus
\begin{equation}\label{red:F}
 t=\min_{0\le\rho\le\infty}F(\rho),\qquad
 F(\rho)=\max_{i:\,r_i\ {\rm exists}}\frac{i\rho+r_i}{n+8\rho}.
\end{equation}
The original weights are feasible and singleton inclusion bounds the
objective below by its largest coordinate, giving
\begin{equation}\label{red:capacity-range}
 \frac1{n+8}\le t\le\alpha<\frac13.
\end{equation}
The compact coordinate $\lambda=8\rho/(n+8\rho)\in[0,1]$
turns each row into $i\lambda/8+(r_i/n)(1-\lambda)$.
The objective is a finite convex maximum of affine functions on a
closed interval, whose endpoints retain both zero-weight faces.

\begin{lemma}[A selector retaining flat minima]\label{red:selector}
If a minimizing face exists, select one.  Otherwise select the left
endpoint of the minimizing interval, with ratio $d\in(0,\infty)$, and
put $p=t$.  There are active rows $k<j$ with
\begin{equation}\label{red:signs}
 k-8p<0\le j-8p.
\end{equation}
Writing $r=r_k$ and $d=A/B$ in lowest positive terms gives
\begin{equation}\label{red:endpoint}
 k\in\{0,1,2\},\quad B\le8-k,\quad
 1\le r\le n,\quad d\le r,\quad
 R=r+kd,\quad p=R/(n+8d),
\end{equation}
and $R\ge\max(1,d)$.
\end{lemma}
\begin{proof}
The minimum set of the convex piecewise-affine objective is a closed
interval.  At its leftmost interior point some active slope is strictly
negative: if all were nonnegative, moving slightly left would lower the
maximum or give an earlier minimizer.  Some active slope is nonnegative,
since otherwise a small move right would lower the maximum.  Inactive
rows stay below the maximum for a sufficiently small move.
At an active row its derivative with respect to $\rho$ has the sign
of $i-8p$, proving \eqref{red:signs}.  As $8p<8/3$, $k\le2$.

The two equalities give $(j-k)d=r_k-r_j$.  Therefore $d$ is rational;
after reduction, $B\mid j-k$ and $B\le8-k$.
Also $r=r_j+(j-k)d\ge d>0$, and $r\le n$.
Singleton inclusion gives $R\ge1$ and $R\ge d$.
\end{proof}

\begin{remark}[The flat biases $1/8$ and $1/4$]\label{red:flats}
The nonnegative sign in \eqref{red:signs} cannot be made strict.
For $n=16$ and row maxima $(3,2,0)$,
\[
 F(\rho)=\frac{\max(3,\rho+2,2\rho)}{16+8\rho}
\]
has minimum $1/8$ precisely on $[1,2]$.
The first and third row inequalities against $1/8$ require $\rho\ge1$
and $\rho\le2$, and the middle row is identically $1/8$.
At the selected left endpoint only rows zero and one are active,
with negative and zero signs.  Original ratio $3/2$ and threshold
$7/2$ realize this original profile.  Writing $s=BR$, the selected
endpoint is
$(n,A,B,s)=(16,1,1,3)$, with $p=1/8$; it is covered by the
low-bias deletion in \eqref{red:deletion}.
For $n=8$ and rows $(5,3,2,0)$,
\[
 F(\rho)=\frac{\max(5,\rho+3,2\rho+2,3\rho)}{8+8\rho}
\]
has minimum $1/4$ on $[3/2,2]$: the row inequalities require,
respectively, $\rho\ge3/2$, $\rho\ge1$, no restriction, and $\rho\le2$.
At the left endpoint only rows zero and two are active, again with
negative and zero signs.  Original ratio $7/4$ and threshold $11/2$
realize this profile.  The selected endpoint is
$(n,A,B,s)=(8,3,2,10)$, with $p=1/4$; this tuple is retained
in Proposition~\ref{red:finite-domain}.
Enlarging a profile after selection may add rows and destroy a flat
interval, as in the first example.  This cannot replace the argument
selecting an endpoint of the original profile.
\end{remark}

At a selected positive endpoint replace $D$ by the full threshold profile
\begin{equation}\label{red:full-profile}
 r_i^*=\min(n,\lfloor R-id\rfloor),\qquad 0\le i\le8,
\end{equation}
omitting rows with $R-id<0$.  It contains $D$.  Each original active
integer equality has ordinary count between zero and $n$, so survives.
In the affine coordinate the preserved active slopes still bracket zero;
the enlarged profile therefore has the same minimum $p$.  In particular,
\begin{equation}\label{red:containment}
 \{X+dY>R\}\subseteq D^c.
\end{equation}
A strict-event bound at bias $p=t$ supplies $\Pr_t(D^c)\ge t$.
Propagation then gives $\Pr_\alpha(D^c)\ge\alpha$, the desired event
for the original weights and original bias.

\subsection{The phases and the exact finite domain}
\begin{proposition}[Enclosing phases]\label{red:phase}
Every selected positive endpoint satisfies
\[
\begin{array}{c|c|c}
 k & R=r+kd,\quad d\le r\le n & B\le8-k\\ \hline
 0 & R=r & 8\\
 1 & R=r+d,\quad p>1/8,\quad R\ge2d & 7\\
 2 & R=r+2d,\quad p>1/4,\quad R\ge3d & 6 .
\end{array}
\]
The global bound $R<3n$ is valid; $R\le2n$ is not valid in general.
\end{proposition}
\begin{proof}
Only the final assertions need more than Lemma~\ref{red:selector}.
The first two phases give $R\le n$ and $R\le2n$.
In phase two, $3(r+2d)<n+8d$ gives $n>3r-2d\ge r$,
so $R\le3r<3n$.
For the smaller bound's failure take $n=8,d=7,R=21,p=21/64$.
The full row maxima are $(8,8,7,0)$, with objective
\[
 \frac{\max(8,\rho+8,2\rho+7,3\rho)}{8+8\rho}.
\]
At $\rho=7$ rows two and three have the common maximum, their
derivative signs are negative and positive, and the other rows are
strictly below.  These affine slopes bracket zero and give the unique
minimum.  This selected endpoint has $R=21>2n=16$.
\end{proof}

The following is an enclosing domain, rather than an assertion that every
tuple is realized by some original weights.

\begin{proposition}[Exact finite endpoint domain]\label{red:finite-domain}
For $1\le n\le99$, form the union over
\begin{equation}\label{red:literal-domain}
 \begin{gathered}
 k\in\{0,1,2\},\quad 1\le B\le8-k,\quad
 1\le A\le Bn,\quad \gcd(A,B)=1,\quad
 1\le r\le n,\quad A\le Br,\\
 s=Br+kA,\quad M=Bn+8A,\quad 3s<M,\quad kM<8s .
 \end{gathered}
\end{equation}
A row $i\in\{0,\ldots,8\}$ is active precisely when
\begin{equation}\label{red:active}
 0\le s-iA\le Bn,\qquad B\mid(s-iA).
\end{equation}
Retain the tuple when the active rows include both a strictly negative
and a nonnegative value of $iM-8s$; deduplicate by $(n,A,B,s)$.
Every selected positive endpoint with $n\le99$ occurs in this union.
The only deletion is
\begin{equation}\label{red:deletion}
 n\ge8,\qquad A\ge B,\qquad 8s\le M,
\end{equation}
justified by Lemma~\ref{ana:low}.  No $A<B$ tuple is deleted.
\end{proposition}
\begin{proof}
At a selected endpoint put $d=A/B$, $R=s/B$, $p=s/M$.
Lemma~\ref{red:selector} supplies \eqref{red:literal-domain};
the active signs become the integer signs $iM-8s$.
Formula \eqref{red:full-profile} gives \eqref{red:active} and preserves
the required active pair.  A row with $s-iA>Bn$ is capped at $n$
and strictly below the threshold; its presence does not make it active.
The union thus contains each selected endpoint.
The deletion means exactly $n\ge8,d\ge1,p\le1/8$.
Its $n\ge8$ guard is essential: $(n,A,B,s)=(1,1,1,1)$, $M=9$,
belongs to the union but lies outside Lemma~\ref{ana:low}.
All reduction arguments hold for $n\ge1$, so multiplicities one
through seven are included directly.
\end{proof}

\begin{lemma}[Canonical ownership]\label{red:canonical}
Each retained tuple in the literal union has a unique representation
whose generating row is its smallest active negative row.
That representation is characterized by
\begin{equation}\label{red:owner}
 k<B\quad\hbox{or}\quad r+A>n .
\end{equation}
Put $\Delta=8r-kn>0$ and $\ell=\lceil\Delta/M\rceil$.
A nonnegative active row exists if and only if
\begin{equation}\label{red:next-active}
 k+\ell B\le8,\qquad r\ge\ell A .
\end{equation}
\end{lemma}
\begin{proof}
Coprimality makes every active row congruent to $k$ modulo $B$.
Its predecessor $k-B$ has ordinary count $r+A$; it is active exactly
when $k\ge B$ and $r+A\le n$, and then has negative sign.
All earlier candidates have negative index or still larger ordinary
count, proving \eqref{red:owner}.  At a congruent row $i=k+hB$,
\[
 iM-8s=B(hM-\Delta),\qquad (s-iA)/B=r-hA.
\]
The first possible nonnegative sign occurs at $h=\ell$.
Its upper ordinary-count bound is automatic and its remaining
activity conditions are \eqref{red:next-active}.  Later candidates
cannot recover a failed index or nonnegative-count condition.
Conversely these tests give an actual negative/nonnegative pair.
The smallest active negative row fixes $k$, then $r=(s-kA)/B$
uniquely.  This proves the mathematical correspondence of canonical
ownership with the literal union.
\end{proof}

\subsection{Reflection at real thresholds}
The support check in reflection matters because eight exceptions allow
$R>2n$.

\begin{lemma}[Binomial mass comparison]\label{red:mass-ratio}
Let $f_j=\Pr[\operatorname{Bin}(n,p)=j]$, $q=1-p$ and
$0\le l<j\le n$.  If $c=(l+j+1)/2\le(n+1)/2$, then
\[
 \frac{f_j}{f_l}\ge
 \left(\frac{p(n+1-c)}{qc}\right)^{j-l}.
\]
In particular $f_j\ge f_l$ when $c\le p(n+1)$ and $p<1/2$.
\end{lemma}
\begin{proof}
The exact ratio is $\prod_{v=l+1}^j p(n+1-v)/(qv)$.
Pair indices $c-u$ and $c+u$; their non-$p/q$ contribution satisfies
\[
 \frac{(n+1-c)^2-u^2}{c^2-u^2}
 \ge\left(\frac{n+1-c}{c}\right)^2
\]
because $n+1-c\ge c$ and the denominators are positive.
An unpaired central factor equals the corresponding base.
Multiplication proves the result.
\end{proof}

\begin{lemma}[Outer reflection and low-bias self-reflection]
\label{red:reflection}
Let $n\ge1$, $d\ge1$, $R\ge\max(1,d)$ and
$p=R/(n+8d)\in(0,1/3)$.
For $X\sim\operatorname{Bin}(n,p)$ set
$\kappa_i=\lfloor R-id\rfloor$, $T_i=\Pr[X>\kappa_i]$.
Then $T_i+T_{8-i}\ge1$ for $0\le i\le3$.
If $p\le1/8$, also $T_2\ge1/2$.
No integrality of $d$ or $R$ is required.
\end{lemma}
\begin{proof}
If $\kappa_{8-i}<0$, the pair bound is immediate.
Otherwise reflect $0\le l\le\kappa_{8-i}$ to
$j=\kappa_i+\kappa_{8-i}+1-l$.
This map is injective and $j>\kappa_i\ge l$.
Its mass-comparison center satisfies
\[
 c=(\kappa_i+\kappa_{8-i}+2)/2\le R-4d+1,
 \qquad
 p(n+1)-(R-4d+1)=8d(1/2-p)-q\ge3-7p>0.
\]
All image indices are in the support, because
\[
 j\le2R-8d+1\le3R-8d<n.
\]
The middle step uses $R\ge1$, and the last $3R<n+8d$.
These bounds also place the source indices and $\kappa_i$ below $n$.
Lemma~\ref{red:mass-ratio} gives $f_j\ge f_l$; summing proves the pair bound.

For the second assertion, if $\kappa_2\ge0$ reflect
$0\le l\le\kappa_2$ to $j=2\kappa_2+1-l$.
Its center is at most $R-2d+1$, with slack
\[
 p(n+1)-(R-2d+1)=(2-8p)d-q\ge1-7p\ge1/8.
\]
The support condition follows from $n\ge8R-8d$:
\[
 n-(2R-4d+1)\ge6R-4d-1\ge2d-1\ge1.
\]
The same injection compares the lower tail to its complement, giving
$T_2\ge1/2$.  If $\kappa_2<0$, the result is immediate.
\end{proof}

\subsection{Faces and return to the original weights}
\begin{lemma}[The compact faces]\label{red:faces}
At $d=0$ the capacity is $p=j/n$ with integers $j\ge1$ and $3j<n$,
and its strict winning event is $\operatorname{Bin}(n,j/n)>j$.
For $n\le99$ these are exactly the $1,584$ face comparisons of
Proposition~\ref{fin:checked}; for $n\ge100$ they satisfy
Lemma~\ref{ana:small}, with $R=np=j\ge1$.
At $d=\infty$ the capacities below $1/3$ are $1/8$ and $1/4$, and
\begin{align*}
 \Pr[\operatorname{Bin}(8,1/8)>1]-1/8
   &=2326919/16777216>0,\\
 \Pr[\operatorname{Bin}(8,1/4)>2]-1/4
   &=4683/65536>0 .
\end{align*}
\end{lemma}
\begin{proof}
At $d=0$ the greatest ordinary count in $D$ determines $j/n$;
singleton inclusion gives $j\ge1$, and \eqref{red:capacity-range}
gives $3j<n$.  Their number for $n\le99$ is
$\sum_{n=1}^{99}\lfloor(n-1)/3\rfloor
=3(0+1+\cdots+32)=1,584$.
At the other face only the exceptional count matters, so the capacity
is a positive integer multiple of $1/8$ less than $1/3$.
The displayed gaps follow by summing binomial masses above one and
two, respectively.  On both faces the strict winning family of the
minimizing vector is contained in $D^c$.
\end{proof}

\begin{proposition}[Composition]\label{red:composition}
For every integer $n\ge1$, $a,b\ge0$, $8a+nb=1$, and independent
$Y\sim\operatorname{Bin}(8,p)$, $X\sim\operatorname{Bin}(n,p)$,
\[
 \Pr[aY+bX>p]\ge p\quad(0<p<1/3),\qquad
 \Pr[aY+bX\ge p]\ge p\quad(0\le p\le1/3).
\]
\end{proposition}
\begin{proof}
At an interior original bias use the successful-bit shortcut or the
compact reduction.  Each selected positive endpoint has
$R\ge\max(1,d)$ and $p=R/(n+8d)\in(0,1/3)$.
For $n\ge100$, Proposition~\ref{ana:closure} covers every $d\ge0$:
the $d\ge1$ branch splits at $p=1/8$ between
Lemmas~\ref{ana:low} and \ref{ana:gaussian}, while
Lemma~\ref{ana:small} covers $0\le d<1$.
For $1\le n\le99$ the endpoint belongs to
Proposition~\ref{red:finite-domain}; it is either deleted by
\eqref{red:deletion} and covered by Lemma~\ref{ana:low}, or retained
and checked by Proposition~\ref{fin:checked}.
Lemma~\ref{red:faces} covers both minimizing faces.
Containment and Lemma~\ref{red:propagation} give the strict-event bound
at the original weights and bias.  The proof directly includes
$n=1,\ldots,7$, equal weights, and either original weight zero;
no class exchange or inherited equal-binomial theorem is needed.

For the upper endpoint fix the weights and let $u<1/3$ increase
to $1/3$.  Finite support makes $\{aY+bX>u\}$ eventually the fixed
family $\{aY+bX\ge1/3\}$, whose product-measure bias is still $u$.
The probability of a fixed family is polynomial in its bias.
Continuity and the interior bound give the weak inequality at $1/3$.
At zero it is immediate; at intermediate biases it follows from
the strict-event result.
\end{proof}

The analytic hypotheses and the finite-domain hypotheses are separate:
the analytic lemmas apply at real thresholds, whereas the bounded
computation uses the rational endpoints in
Proposition~\ref{red:finite-domain}.
This argument is standalone with respect to the $K_1$--$K_7$ and
equal-binomial candidate results.  Its analytic part still uses the
precisely stated classical estimates of Doerr~\cite{Doerr} and
Schulz~\cite{Schulz}.
The first conclusion's strictness concerns the event; equality of
its probability with $p$ is allowed.

\section{Analytic closure outside the finite remainder}\label{ana:section}

The capacity reduction leaves a binomial threshold with eight exceptional
coordinates.  Throughout this section, $n$ is a positive integer,
$d\ge0$, $R\ge\max(1,d)$, and
\[
 p=\frac{R}{n+8d}\in(0,1/3),\qquad q=1-p,\qquad
 X\sim\Bin(n,p),\quad Y\sim\Bin(8,p),
\]
where $X$ and $Y$ are independent.  Write $H=\Pr[X+dY>R]$.
The main analytic conclusion is the following.

\begin{proposition}[Large ordinary class]\label{ana:closure}
If $n\ge100$, then $H>p$ for every $d\ge0$ satisfying the hypotheses above.
In particular this statement includes the face $d=0$.
\end{proposition}

The proof has three parts.  When $d\ge1$ and $p\le1/8$, reflection and a
quarter-tail estimate suffice, even for $n\ge8$.  For $d\ge1$ and larger
biases, we combine three retained binomial tails before applying a normal
approximation.  Their combined error costs only one approximation bound.
The relative sizes of the two remaining Gaussian shifts reverse at
$p=5/16$; an exact coefficient inequality handles that reversal.  Finally,
when $d<1$, averaging a second-order Gaussian bound over $Y$ controls all
but a small-mean region, where one explicit binomial mass suffices.

\subsection{Source estimates and the weighted tail bound}

We use the following two published estimates, with their hypotheses stated
at the points where they enter.  For $X\sim\Bin(n,p)$, $n\ge1$ and
$0<p<1$, Doerr's Theorem~10 in arXiv version~4~\cite{Doerr} gives
\begin{equation}\label{ana:doerr}
 \Pr[X>np]\ge\frac14\qquad\text{if }np\ge\log(4/3).
\end{equation}
Schulz's Theorem~1~\cite{Schulz}, for the same binomial domain, gives
uniformly over every real $s$
\begin{equation}\label{ana:schulz}
 \left|\Pr[X\le s]-\Phi\!\left(\frac{s-np}{\sqrt{npq}}\right)\right|
 <\delta:=\frac{41}{100}\frac{p^2+q^2}{\sqrt{npq}}.
\end{equation}
Here $\Phi$ is the standard normal distribution function and
$\phi=\Phi'$ its density.  Schulz's original constant is
$(\sqrt{10}+3)/(6\sqrt{2\pi})<41/100$.  For example,
$\sqrt{10}<3163/1000$ and $\sqrt{2\pi}>1253/500$ imply the bound
$6163/15036<41/100$.  The cited theorem has numerator $p^2+q^2$,
ordinary variance normalization $\sqrt{npq}$, and no continuity
correction.  The support record identifies the inspected source edition
and printed theorem pages; the source proofs are imported results.
For $\xi\sim\operatorname{Bernoulli}(p)$,
$\mathbb E|\xi-p|^3=pq(p^2+q^2)$ and $\operatorname{Var}(\xi)=pq$; hence
$\mathbb E|\xi-p|^3/(\operatorname{Var}(\xi)^{3/2}\sqrt n)
=(p^2+q^2)/\sqrt{npq}$, confirming the Bernoulli normalization
in the cited bound.

For $0\le i\le8$, set
\[
 w_i=\binom8i p^iq^{8-i},\qquad
 T_i=\Pr[X>R-id]=\Pr[X>\lfloor R-id\rfloor].
\]
The tails $T_i$ are nondecreasing in $i$, and $H=\sum_{i=0}^8w_iT_i$.
Introduce the following polynomials in $p$, with $z=pq$:
\begin{align}
 K&=w_6+w_7+w_8-p,\notag\\
 D_1&=w_1-w_7=8z(q-p)(1-4z+3z^2),\notag\\
 D_2&=w_2-w_6=28z^2(q-p)(1-2z),\label{ana:coefficients}\\
 C&=w_3+w_4+w_5=14z^3(4-3z).\notag
\end{align}
Since $0<p<1/3$, $w_0-w_8,D_1,D_2,C$ are positive.  Also
\begin{equation}\label{ana:coefficient-budget}
 D_1+D_2+C\le1,\qquad D_2+C\le1.
\end{equation}
Indeed the first sum equals $w_1+\cdots+w_5-w_6-w_7$, and the
second equals $w_2+\cdots+w_5-w_6$.

\begin{lemma}[Three retained tails]\label{ana:weighted}
If $d\ge1$, then
\begin{equation}\label{ana:weighted-equation}
 H-p\ge(w_0-w_8)T_0+K+D_1T_1+D_2T_2+CT_3.
\end{equation}
\end{lemma}
\begin{proof}
Lemma~\ref{red:reflection} gives $T_i+T_{8-i}\ge1$ for $i=0,1,2$.
For example, the pair $(1,7)$ contributes at least
$w_7+(w_1-w_7)T_1$.  Summing the three outer pairs leaves
$w_3T_3+w_4T_4+w_5T_5\ge CT_3$.  Subtracting $p$ proves the formula.
This is why the middle coefficient is the sum $w_3+w_4+w_5$.
\end{proof}

Put $x=d/\sqrt{npq}$ and $\Q(t)=1-\Phi(t)$.  Because
$R=np+8pd$, \eqref{ana:schulz} implies
\begin{equation}\label{ana:tail-normal}
 |T_i-\Q((8p-i)x)|<\delta.
\end{equation}
This applies to real cuts, including cuts outside the binomial support.
The identity between the two strict tail events defining $T_i$ means
that no extra floor error is present.  By
\eqref{ana:coefficient-budget}, replacing all three retained tails by
their Gaussian approximations incurs at most $\delta$, rather than
$3\delta$.

\subsection{Low bias}

\begin{lemma}[Low bias, all $n\ge8$]\label{ana:low}
If $n\ge8$, $d\ge1$, and $0<p\le1/8$, then
\[
 H-p\ge\frac{25263}{32768}\,p>0.
\]
\end{lemma}
\begin{proof}
The self-reflection conclusion of Lemma~\ref{red:reflection} gives
$T_2\ge1/2$, hence $T_3\ge1/2$.  Since $R\ge1$ and $R\ge d$,
\[
 R(n+8)-(n+8d)=n(R-1)+8(R-d)\ge0.
\]
Consequently $np\ge n/(n+8)\ge1/2>\log(4/3)$, so Doerr's
estimate~\eqref{ana:doerr} applies.  The cut
$R-d=np+(8p-1)d$ is at most $np$, and therefore $T_1\ge1/4$.
Drop the nonnegative $T_0$ term from \eqref{ana:weighted-equation}:
\begin{align*}
 H-p&\ge K+D_1/4+D_2/2+C/2\\
 &=p-14p^3+35p^4-42p^5+28p^6-8p^7\\
 &\ge p\left(1-\frac{14}{64}-\frac{42}{4096}
                   -\frac8{262144}\right)
   =\frac{25263}{32768}\,p.
\end{align*}
The last line drops positive terms and bounds each remaining negative
term using $p\le1/8$.  Its strict positivity is independent of $T_0$,
which can vanish when $R\ge n$.
\end{proof}

\subsection{Gaussian chambers for $d\ge1$}

We first record the elementary calculus criterion needed for the upper
bias interval.  It is a two-term comparison, not a claim that arbitrary
Gaussian sums attain their minima at endpoints.

\begin{lemma}[Two Gaussian terms]\label{ana:two-gaussian}
Let $\gamma_1,\gamma_2,\theta>0$ and $\eta\ge0$, let $K$ be real, and set
$E(x)=K+\gamma_1\Q(\eta x)+\gamma_2\Phi(\theta x)$ for $x\ge0$.
If $0<\eta\le \theta$, then
\[
 E(x)\ge\min\{E(0),\lim_{t\to\infty}E(t)\}.
\]
If $\theta\le \eta$ and $\gamma_2\theta\ge \gamma_1\eta$, then $E$ is nondecreasing and
$E(x)\ge E(0)$.  If $\eta=0<\theta$, $E$ is also nondecreasing.
\end{lemma}
\begin{proof}
For positive $\eta,\theta$, the ratio of the positive term of $E'$ to the
magnitude of its negative term is
\[
 \frac{\gamma_2\theta\phi(\theta x)}{\gamma_1\eta\phi(\eta x)}
 =\frac{\gamma_2\theta}{\gamma_1\eta}\exp\!\left(\frac{\eta^2-\theta^2}{2}x^2\right).
\]
When $\theta>\eta$ this ratio decreases, so a derivative sign change can only
be from positive to negative.  Every minimum is thus bounded by the two
endpoint values.  When $\eta=\theta$, the derivative has constant sign or
vanishes identically.  When $\theta\le \eta$ and $\gamma_2\theta\ge \gamma_1\eta$, the ratio is at
least one for every $x\ge0$.  The case $\eta=0$ follows directly from
$E'(x)=\gamma_2\theta\phi(\theta x)>0$.
\end{proof}

\begin{lemma}[Middle-bias analytic bound]\label{ana:gaussian}
If $n\ge100$ and $d\ge1$, then
\[
 H-p>\begin{cases}
 29/1000,&1/8\le p\le1/4,\\
 681/102400,&1/4\le p<1/3.
 \end{cases}
\]
No bound $R\le2n$ is assumed.
\end{lemma}
\begin{proof}
For $p\in[1/8,1/4]$, drop only the $T_0$ term in
\eqref{ana:weighted-equation}.  With
\[
 u=8p-1\ge0,\qquad v=2-8p\ge0,\qquad \theta=3-8p>0,
 \qquad \tau=\Q(ux)\in[0,1/2],
\]
equations~\eqref{ana:tail-normal} and
\eqref{ana:coefficient-budget} give
\begin{equation}\label{ana:lower-gaussian}
 H-p>E-\delta,\qquad
 E=K+D_1\tau+D_2\Phi(vx)+C\Phi(\theta x).
\end{equation}
If $p\in[1/8,3/16]$, then $v,\theta\ge u$.  Hence
$\Phi(vx),\Phi(\theta x)\ge1-\tau$, and minimizing the resulting affine
function over $0\le\tau\le1/2$ gives
\[
 E\ge\min\{K+D_2+C,\ K+(D_1+D_2+C)/2\}.
\]
If $p\in[3/16,1/4]$, then $v\ge0$ and $\theta\ge u$, so instead
\[
 E\ge\min\{K+D_2/2+C,\ K+(D_1+D_2+C)/2\}.
\]
These arguments include $u=0$, $v=0$, and the common chamber boundary.
The exact polynomial certificates in Section~\ref{ana:certificates}
give the respective lower bounds
\[
 \frac{2325547}{16777216},\quad
 \frac{819}{4096},\quad
 \frac{558063051}{4294967296},
\]
each greater than $129/1000$.  On this interval $z=pq\ge7/64$.
The function $(1-2z)/\sqrt z$ decreases for $z>0$, so
\[
 \delta\le\frac{41}{16\sqrt{7n}}
 \le\frac{41}{160\sqrt7}<\frac1{10}.
\]
The strict last comparison follows by squaring, since
$168100<179200$.  Equation~\eqref{ana:lower-gaussian} now gives
$H-p>29/1000$.

For $p\in[1/4,1/3)$, drop the $T_0$ and $T_1$ terms in
\eqref{ana:weighted-equation}.  Set $\eta=8p-2\ge0$ and
$\theta=3-8p>0$.  Then
\begin{equation}\label{ana:upper-gaussian}
 H-p>E-(D_2+C)\delta\ge E-\delta,\qquad
 E=K+D_2\Q(\eta x)+C\Phi(\theta x).
\end{equation}
For $p\in(1/4,5/16)$ we have $\theta>\eta>0$, so
Lemma~\ref{ana:two-gaussian} gives
\begin{equation}\label{ana:upper-endpoints}
 E\ge\min\{K+(D_2+C)/2,\ K+C\}.
\end{equation}
At $p=1/4$, $\eta=0$ and $E$ is nondecreasing, so
$E\ge E(0)=K+(D_2+C)/2$ and the same lower bound is valid.
At $p=5/16$, $\eta=\theta=1/2$ and the constant derivative-ratio case applies.

The shift order reverses above $5/16$: now $\eta\ge \theta>0$.  The required
replacement for an endpoint-minimum argument is the exact inequality
\begin{equation}\label{ana:derivative-condition}
 C(3-8p)-D_2(8p-2)\ge0\qquad(5/16\le p\le1/3).
\end{equation}
Section~\ref{ana:certificates} proves that its quotient by $1-3p$
is positive on this interval; at $p=1/3$ we have $C=2D_2$,
so the numerator vanishes there.
Thus for $5/16\le p<1/3$, Lemma~\ref{ana:two-gaussian} makes $E$
nondecreasing, with
$E\ge E(0)=K+(D_2+C)/2$.
The two polynomials in \eqref{ana:upper-endpoints} have exact lower
bounds on $[1/4,1/3]$
\[
 K+(D_2+C)/2\ge\frac{273}{4096},\qquad
 K+C\ge\frac{4683}{65536}>\frac{273}{4096}.
\]
Finally $z\ge3/16$ implies
\[
 \delta\le\frac{41}{40\sqrt{3n}}
 \le\frac{41}{400\sqrt3}<\frac3{50},
\]
where the strict last comparison squares to $1681<1728$.
Equation~\eqref{ana:upper-gaussian} yields
\[
 H-p>\frac{273}{4096}-\frac3{50}=\frac{681}{102400}.
\]
The endpoint $p=1/3$ was used only to certify polynomial signs; it
is excluded from the strict-event statement.
\end{proof}

\subsection{Small ratios, including the zero face}

\begin{lemma}[Small ratios]\label{ana:small}
If $n\ge100$, $0\le d<1$, and $R\ge1$, then $H>p$.
\end{lemma}
\begin{proof}
Condition on $Y$ in \eqref{ana:schulz} and use symmetry of the normal
distribution.  The random argument
\[
 t=\frac{(Y-8p)d}{\sqrt{npq}}
\]
has mean zero and second moment $8d^2/n$.  Since
$\sup_t|\Phi''(t)|=\phi(1)<1/4$, Taylor's theorem at zero gives
the global bound
\[
 \Phi(t)\ge\frac12+\phi(0)t-\frac{t^2}{8}.
\]
It follows that
\begin{equation}\label{ana:taylor-mixture}
 H>\frac12-\frac{d^2}{n}-\delta
   >\frac12-\frac1{100}-\delta.
\end{equation}
For $p\in[1/8,1/3)$, $p^2+q^2\le25/32$ and $pq\ge7/64$;
therefore
\[
 \delta\le\frac{41}{16\sqrt{7n}}<\frac{41}{400},
 \qquad H>\frac{31}{80}>\frac13>p,
\]
using $\sqrt{7n}\ge\sqrt{700}>25$.
For $p\le1/8$ and $np\ge4$, we have
$npq\ge7/2>(9/5)^2$ and $p^2+q^2\le1$.  Hence
\[
 \delta<\frac{41}{180},\qquad
 H>\frac12-\frac1{100}-\frac{41}{180}
   =\frac{59}{225}>\frac18\ge p.
\]

It remains to handle $np<4$.  Then $p<4/n\le1/25$ and
\[
 1\le R=p(n+8d)<4+\frac{32}{n}<5.
\]
Put $\nu=\lfloor R\rfloor\in\{1,2,3,4\}$, $m=\nu+1\le5$, and
$p_0=\nu/(n+8)$.  Since $d<1$, $p\ge p_0$; also $np\le R<m$,
so $p<m/n$.  The mass $\Pr[\Bin(n,p)=m]$ is increasing for
$0<p<m/n$, as follows by differentiating $p^m(1-p)^{n-m}$.
The event $X=m$ always implies $X+dY>R$, whence
\[
 H\ge\Pr_p[X=m]\ge\Pr_{p_0}[X=m].
\]
Let $\zeta=(n-4)/(n+8)\in(0,1)$.  Each of the $m$ falling-factorial
factors in $\binom nm$ is at least $n-4$, giving a factor at least
$\zeta^m\ge\zeta^5$ after multiplication by $p_0^m$.
For the remaining factor, $\log(1-v)\ge-v/(1-v)$ for $0<v<1$
gives
\[
 n\log(1-p_0)\ge-\frac{n\nu}{n+8-\nu}>-\nu.
\]
Thus $(1-p_0)^{n-m}>(1-p_0)^n>e^{-\nu}>3^{-\nu}$, and
\[
 H>\frac{\nu^{\nu+1}}{(\nu+1)!\,3^\nu}\,\zeta^5.
\]
For $\nu=1,2,3,4$, the prefactors are respectively
$1/6,4/27,1/8,128/1215$, all at least $128/1215$.
For $n\ge100$, $\zeta\ge8/9$ and $(8/9)^5>1/2$, so
\[
 H>\frac{64}{1215}>\frac1{25}>p.
\]
This includes $d=0$; its mixture variance is zero, and the singleton
condition at that face is the stated $R=np\ge1$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{ana:closure}]
For $d<1$, apply Lemma~\ref{ana:small}.  For $d\ge1$, apply
Lemma~\ref{ana:low} if $p\le1/8$ and
Lemma~\ref{ana:gaussian} if $p\ge1/8$.
The overlaps include $p=1/8$, $p=1/4$, $d=1$, and $n=100$;
none is removed by an open chamber boundary.
\end{proof}

\section{Exact finite closure}\label{sec:finite}
The analytic estimates leave only $1\le n\le99$ and the compact
binomial faces in that range. We state the checked predicate explicitly
so that the computation can be read against the capacity reduction.
For a canonical tuple $(n,A,B,s)$ from
Proposition~\ref{red:finite-domain}, put $M=Bn+8A$ and define
\begin{equation}\label{eq:integer-predicate}
 N(n,A,B,s)=
 \sum_{i=0}^{8}\ \sum_{\substack{0\le j\le n\\Ai+Bj>s}}
 \binom8i\binom nj s^{i+j}(M-s)^{n+8-i-j}.
\end{equation}
The capacity bias is $p=s/M$. Hence
\[
 H=\frac{N(n,A,B,s)}{M^{n+8}},\qquad
 H\ge p\quad\Longleftrightarrow\quad
 N(n,A,B,s)\ge sM^{n+7}.
\]
This formula includes negative cuts and full tails without any
floating-point threshold test. The only analytic deletion is
\[
 n\ge8,\qquad A\ge B,\qquad 8s\le M,
\]
which is exactly the region covered by Lemma~\ref{ana:low}.
In particular no $n<8$ endpoint is deleted by that lemma.

\begin{proposition}[Exact finite verification]\label{fin:checked}
For $n=1,\ldots,99$, the selected canonical universe contains
$528{,}524$ tuples. The stated low-bias deletion removes $47{,}924$,
leaving $480{,}600$ distinct tuples. Every remaining tuple satisfies
$N>sM^{n+7}$. Also, for every $1\le n\le99$ and integer $j\ge1$
with $3j<n$,
\begin{equation}\label{eq:face-integer}
 \sum_{\ell=j+1}^{n}\binom n\ell
      j^{\ell}(n-j)^{n-\ell}>j n^{n-1}.
\end{equation}
There are $1{,}584$ such face comparisons.
\end{proposition}
\begin{proof}[Computational proof]
Two complete exact implementations generated the endpoint universe and
evaluated the integer predicate and all face comparisons. The first
uses canonical-owner generation and powers/prefix sums; the second
uses a literal union of phase lists and recurrence/suffix sums.
For all 99 values of $n$, their canonical input digests and the digests of full exact
numerator/target streams agree, as do all extrema and tied witnesses.
Both runs have zero failures and zero equalities. The code, exact records, correspondence checks and controls are retained
in the companion's \file{finite/} directory. \file{verify_saved.py}
checks saved identities/correspondence and regenerates the excluded
input complement; it does not recompute all probabilities. The two
full runners provide the original decisive regeneration routes. A separately
written Claude implementation generated the same universe directly from
the defining active-row condition, without the phase or canonical-owner
rules, and reproduced all exact comparisons, stream digests and minimum
values with first witnesses. Its returned functions were also replayed
locally with tie and witness instrumentation; this is a replay of that
implementation, not a fourth separately authored checker.
The shared provider of the two internal implementations, the shared
specification of all three and the precise scope of resume validation are
stated in the verification report. Hashes identify records; the
mathematical content is the exact integer comparison above and the
coverage proof, not the digest by itself.
\end{proof}

For audit anchors, the minimum endpoint probability-to-bias ratio is
$72997767/62500000$, and the minimum absolute endpoint surplus is
$31493301/625000000$, both uniquely at $(n,A,B,s)=(2,1,1,3)$.
The face minimum ratio is $67/64$, with surplus $3/256$, uniquely at
$(n,j)=(4,1)$. These are extrema of the specified finite sets.
The endpoint witness is already within the older small-class scope,
and the face witness is the familiar four-equal case. Neither yields a
new global sharp bound for the additional $n\ge8$ unequal-weight family.

\section{Scope, further extensions, and assurance}\label{sec:assurance}
\paragraph{Scope and further directions.}
The conclusion concerns a fixed eight-member weight class and arbitrary
other multiplicity. It does not prove the inequality for all two-valued
vectors, a positive uniform surplus for original weights, a global
equality classification, or the strict-event endpoint at $p=1/3$.
The Gaussian coefficient diagnostic may help inspect other fixed
families, but no general induction is asserted. The reported finite minima
are anchors for the finite computation, not sharp original-weight
extrema. A union statement for class sizes one through eight would
still use the earlier family results; the present proof does not verify
them.

\paragraph{Research standard, status and verification.}
The \emph{AI Assisted Mathematical Research Public Release Standard}
(AIM-R), version 2.6, editorial edition 2~\cite{AIMR}, is the author's
own published research and verification protocol. It is not external
accreditation. The principal theorem and new supporting lemmas remain
candidates. Written reduction and analytic arguments, exact polynomial
certificates, complete exact finite computations and scoped adversarial AI
review support their stated scopes. Complete mechanical or qualified human coverage of the general
arguments is still missing for established status. The matching
\file{PUBLIC_RESEARCH_ASSURANCE_RECORD.md},
\file{CLAIM_PREMISE_MATRIX.json} and \file{VERIFICATION_REPORT.md}
identify each component's evidence, trust base and remaining checks.
The writing guide~\cite{Guide} applies to this new manuscript.

\paragraph{AI assistance and actual human assessment.}
OpenAI Codex assisted with mathematical derivation, programming, source
assessment, participating examination and exposition. Robert Barritz
directed scope and checking and retains release and correction
responsibility. No human mathematical examination or formal verification
is recorded. Claude Opus 5.5 (Anthropic) provided proof-aware adversarial review of
preparation R2 (3 November 2026) and a follow-up examination of the R3
corrections (4 November 2026), and separately regenerated the finite remainder.
Its source, code and prior-exposure limits are recorded in the support.
OpenAI Codex also provided a fresh-context exposition audit at the
recorded scope. Detailed context, provider and implementation exposure
is in the support record.

\paragraph{Tools and computational resources.}
The decisive finite checks use Python standard-library exact integers;
polynomial checks use exact fractions. The normal approximations have
explicit rigorous error bounds. LaTeX produces the manuscript. Replay
requires no external AI service, solver, accelerator or theorem prover.
Original Windows jobs ran under family-wide memory/CPU containment;
measured runtimes and resource limits are in the report. AI-service
inference resources were not measured.

\paragraph{Reproducibility and supporting material.}
The companion \file{eight_exceptional_support_v1.zip}, Version 1
(internal preparation R3, deposit correction 1), contains
this exact article, proof sources, the verification report, claim map,
source-scope notes and retained finite evidence and code. Its
\file{README.md} distinguishes identity/record readback, exact polynomial
checking and the two full finite regenerations. Inspection needs no
private conversation. Completed checks and remaining review and release duties are distinguished
in \file{REMAINING_DUTIES.json}. This intended preprint edition is
identified by the accompanying file manifest and edition record.

\paragraph{Reuse and declarations.}
Original material is offered under CC0 1.0 Universal. Cited and other
third-party material retains its applicable rights. Inspection of a
source confers no redistribution right.

\paragraph{Corrections.}
Reports may be sent to Robert Barritz through
\url{https://tally.so/r/XxVr7O}, identifying this edition and affected
statement. Released editions will be preserved and substantive
corrections linked to affected versions. The support records the
correction process.

\appendix
\section{Exact polynomial certificates}\label{ana:certificates}

For completeness, we give rational certificates for every polynomial
bound used in the Gaussian chambers.  This makes the numerical margins
inspectable without floating-point optimization.  Define
\begin{align*}
 L_1&=K+D_2+C,& L_0&=K+(D_1+D_2+C)/2,\\
 L_2&=K+D_2/2+C,& U_0&=K+(D_2+C)/2,\\
 U_\infty&=K+C,& G&=C(3-8p)-D_2(8p-2),\\
 J&=G/(1-3p).
\end{align*}
The last quotient is a polynomial, including at $p=1/3$ by its
polynomial continuation.  The following table lists the coefficients
of $1,p,\ldots,p^8$; for $G$ the final coefficient of $p^9$ is $336$.
\begin{center}
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{c|rrrrrrrrr}
 & $1$&$p$&$p^2$&$p^3$&$p^4$&$p^5$&$p^6$&$p^7$&$p^8$\\ \hline
 $L_1$&0&$-1$&28&$-112$&210&$-224$&112&8&$-21$\\
 $L_0$&0&3&$-14$&28&$-35$&28&$-14$&4&0\\
 $L_2$&0&$-1$&14&$-28$&0&56&$-84$&64&$-21$\\
 $U_0$&0&$-1$&14&$-56$&105&$-112$&70&$-20$&0\\
 $U_\infty$&0&$-1$&0&56&$-210$&336&$-280$&120&$-21$\\
 $G$&0&0&56&$-392$&1106&$-1792$&1652&$-392$&$-574$\\
 $J$&0&0&56&$-224$&434&$-490$&182&154&$-112$
\end{tabular}
\end{center}
In particular $G=(1-3p)J$ can be checked by multiplication.

Here is the certificate convention.  For degree at most $m$, substitute
$p=p_-+(p_+-p_-)t$ and write
\[
 P(p_-+(p_+-p_-)t)=\sum_{j=0}^m \beta_j\binom mj t^j(1-t)^{m-j},
 \qquad 0\le t\le1.
\]
The basis functions are nonnegative and sum to one, so
$P(p)\ge\min_j \beta_j$ on $[p_-,p_+]$.
For a direct check from power coefficients $P(p)=\sum_{\ell=0}^m c_\ell p^\ell$,
the conversion is
\begin{equation}\label{ana:bernstein-conversion}
 \alpha_r=(p_+-p_-)^r\sum_{\ell=r}^m c_\ell\binom\ell r p_-^{\ell-r},
 \qquad
 \beta_j=\sum_{r=0}^j\alpha_r\frac{\binom jr}{\binom mr}.
\end{equation}
Use degree $m=8$ throughout except $m=9$ for $G$.
The full Bernstein vectors, in increasing index order, are as follows:
\begin{align*}
 L_1, [1/8,3/16]:\quad
 (&\tfrac{2325547}{16777216},\tfrac{5211513}{33554432},
   \tfrac{11560019}{67108864},\\[-2pt]
 &\tfrac{25404337}{134217728},\tfrac{55359547}{268435456},
   \tfrac{119718697}{536870912},\\[-2pt]
 &\tfrac{257116643}{1073741824},\tfrac{548751841}{2147483648},
   \tfrac{1164516171}{4294967296});\\[3pt]
 L_0, [1/8,1/4]:\quad
 (&\tfrac{106533}{524288},\tfrac{889671}{4194304},
   \tfrac{228093}{1048576},\\[-2pt]
 &\tfrac{230617}{1048576},\tfrac{28805}{131072},
   \tfrac{56987}{262144},\\[-2pt]
 &\tfrac{13967}{65536},\tfrac{13581}{65536},\tfrac{819}{4096});\\[3pt]
 L_2, [3/16,1/4]:\quad
 (&\tfrac{558063051}{4294967296},\tfrac{152469817}{1073741824},
   \tfrac{41381059}{268435456},\\[-2pt]
 &\tfrac{11162497}{67108864},\tfrac{2994107}{16777216},
   \tfrac{798921}{4194304},\\[-2pt]
 &\tfrac{212147}{1048576},\tfrac{56081}{262144},\tfrac{14763}{65536});\\[3pt]
 U_0, [1/4,1/3]:\quad
 (&\tfrac{273}{4096},\tfrac{6809}{98304},\tfrac{5255}{73728},\\[-2pt]
 &\tfrac{2009}{27648},\tfrac{1015}{13824},\tfrac{143}{1944},\\[-2pt]
 &\tfrac{1705}{23328},\tfrac{5041}{69984},\tfrac{154}{2187});\\[3pt]
 U_\infty, [1/4,1/3]:\quad
 (&\tfrac{4683}{65536},\tfrac{1069}{12288},\tfrac{1265}{12288},\\[-2pt]
 &\tfrac{61}{512},\tfrac{13}{96},\tfrac{131}{864},\\[-2pt]
 &\tfrac{1955}{11664},\tfrac{475}{2592},\tfrac{434}{2187});\\[3pt]
 G, [5/16,1/3]:\quad
 (&\tfrac{406835275}{4294967296},\tfrac{4907072555}{57982058496},
   \tfrac{809041177}{10871635968},\\[-2pt]
 &\tfrac{87094213}{1358954496},\tfrac{5126407}{95551488},
   \tfrac{6178517}{143327232},\\[-2pt]
 &\tfrac{16157}{497664},\tfrac{6083}{279936},\tfrac{644}{59049},0);\\[3pt]
 J, [5/16,1/3]:\quad
 (&\tfrac{406835275}{268435456},\tfrac{4907072555}{3221225472},
   \tfrac{115577311}{75497472},\\[-2pt]
 &\tfrac{87094213}{56623104},\tfrac{5126407}{3317760},
   \tfrac{6178517}{3981312},\\[-2pt]
 &\tfrac{16157}{10368},\tfrac{6083}{3888},\tfrac{10304}{6561}).
\end{align*}
Their minima are respectively
\[
 \frac{2325547}{16777216},\quad\frac{819}{4096},\quad
 \frac{558063051}{4294967296},\quad\frac{273}{4096},\quad
 \frac{4683}{65536},\quad0,\quad\frac{406835275}{268435456}.
\]
The first three exceed $129/1000$.  The positive lower bound for $J$
also proves \eqref{ana:derivative-condition} strictly for $p<1/3$.
The support supplies exact rational expansion and reverse-expansion
checks of these vectors.  These finite algebra checks certify the
displayed polynomial identities and interval bounds; they do not
mechanically verify the general analytic proof or its source premises.

\end{document}